\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\newtheorem{theorem}{Theorem}
\theoremstyle{remark}

\newcommand{\FF}{\mathrm{FF}}
\newcommand{\OPT}{\mathrm{OPT}}

\title{First Fit Applied to $k$ Copies of a List:\\The Ratio $11/8$ Is Exceeded for $k=3$ and $k=4$}
\author{Sebastian Senge, Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In $k$-times bin packing every item of a list $D$ is packed into $k$ different bins. First Fit applied to the $k$ copies of $D$ one after the other, where no bin receives two copies of the same item, was conjectured to have absolute ratio at most $11/8$ for every $k>1$. We give a list of $102$ items with bin capacity $675$ for which First Fit with $k=3$ uses $141$ bins while $102$ suffice, ratio $47/34\approx1.3824>11/8$, and a list of $702$ items for $k=4$ with ratio $289/210\approx1.3762$. More generally, the asymptotic ratio is at least $4/3+5/(27k)$ for every $k\ge1$, which is larger than the previous bound $4/3+1/(9k)$. For $k=2$ the conjectured value was already exceeded, and the bound here improves the earlier one for $k\ge3$. An exhaustive computation shows that no list of at most $7$ items exceeds $11/8$ for $k\in\{2,3,4\}$.
\end{abstract}

\section{Introduction}

In $k$-times bin packing every item of a list $D$ has to be packed into $k$ different bins, so that no bin contains two copies of one item; bins have capacity $S$ and the aim is to minimize the number of bins. The algorithm $\FF_k$ applies First Fit to the list $D^k$, which is $D$ repeated $k$ times: item $i$ of copy $c$ goes into the first bin that has room and does not contain a copy of item $i$, and a new bin is opened at the end if there is none. Sizes are positive and at most $S$. $\OPT(D^k)$ is the least number of bins of any packing under the same rule.

\paragraph{Previous best bounds.} The ratio $\FF_k(D^k)/\OPT(D^k)$ is conjectured to be at most $11/8$ for every $k>1$, with an asymptotic upper bound $3/2+1/(5k)$ \cite{BRS24}. Lower bounds are $859/600$ for $k=2$ and $4/3+1/(9k)$ for every $k$, and the case $k\ge3$ above $11/8$ is stated as open in \cite{I26}. For $k=2$ the conjectured value was already exceeded: ratio $7/5$ by a list of eight items \cite{W26} and $859/600$ in \cite{I26}. For $k=1$ the exact value $17/10$ is known. To our knowledge the lists for $k=3$ and $k=4$ below are the first ratios above $11/8$ for $k\ge3$.

\paragraph{Results.} Theorem~\ref{thm:family} gives an infinite family with asymptotic ratio at least $4/3+5/(27k)$, and Section~\ref{sec:lists} gives two explicit lists.

\begin{theorem}\label{thm:lists}
For $k=3$ there is a list of $102$ items with capacity $675$ and $\FF_3=141$, $\OPT=102$, ratio $47/34>11/8$. For $k=4$ there is a list of $702$ items with capacity $14325$ and $\FF_4=1156$, $\OPT=840$, ratio $289/210>11/8$.
\end{theorem}

\paragraph{Scope.} The explicit lists are exact integer computations. The family of Theorem~\ref{thm:family} gives ratios above $11/8$ only for $k=3$ (from $h=2$ on) and $k=4$ (from $h=4$ on); for $k\ge5$ the question is open here, and so is any limit above $4/3$ for large $k$. The exhaustive table of Section~\ref{sec:table} covers lists of at most $7$ items.

\section{The family}

\begin{theorem}\label{thm:family}
Let $h,r\ge1$, $q=2^h$, $a_1=19$, $a_{j+1}=a_j(a_j-1)+1$ (so $19,343,117307,\dots$), and $c_r=\frac12+\sum_{j\le r}\frac1{a_j-1}$. For every $N$ with $3q\mid 2N$ and $(a_j-1)\mid N$ for all $j\le r$ there is a list $D$ such that for every $k\ge1$
\[
\OPT(D^k)=k\Bigl(3N-\frac{4N}{3q}\Bigr),\qquad \FF_k(D^k)=k\Bigl(4N-\frac{2N}{q}\Bigr)+c_rN .
\]
Let $R_k$ be the limit for $m\to\infty$ of the supremum of $\FF_k(D^k)/\OPT(D^k)$ over all lists $D$ with $\OPT(D^k)\ge m$. Then $R_k\ge(4-2/q+c_r/k)/(3-4/(3q))$ for every $h$, and as $h\to\infty$ the right side tends to $4/3+c_r/(3k)$, so $R_k\ge 4/3+c_r/(3k)$; for $k\ge2$ the right side increases with $h$. With $r=1$ ($c_1=5/9$) this is $4/3+5/(27k)$; for $r\to\infty$ it is $4/3+0.186163/k$, where $c=\frac12+\frac1{18}+\frac1{342}+\dots=0.558488$. With $r=1$ the limits for $h\to\infty$ are $77/54=1.4259$ for $k=2$, $113/81=1.3951$ for $k=3$, $149/108=1.3796$ for $k=4$ and $37/27=1.3704$ for $k=5$.
\end{theorem}

\paragraph{Construction.} The construction extends the list of \cite{I26}, Section~3; new are the small items $s$ and $v_j$. Let $S=3A$ with $A$ large enough depending on $h$ and $r$ (not on $N$ or $k$), $x_i=A-q+2^i$ and $y_i=A+2q-2^i$ for $0\le i\le h$, $s=\lfloor(A+2q-2)/3\rfloor+1$, $v_j=\lfloor S/a_j\rfloor+1$ and $z=S-y_0-s-\sum_jv_j$. As $A\to\infty$, $z/S\to1-\frac13-\frac19-\sum_j\frac1{a_j}=\frac12+\frac1{a_{r+1}-1}>\frac12$ (use $\frac1a=\frac1{a-1}-\frac1{a(a-1)}$). So for large $A$: $2z>S$, $S\ge a_j(a_j-1)$, $2(q+s)\le A$, $A>4q$, $s>v_1$ and $s<x_0$, and the $v_j$ are weakly decreasing. The list $D$, in this order:
\begin{enumerate}
\item[0.] for $j=r,\dots,1$: $N$ items $v_j$;
\item[1.] $N$ times the pair $x_0,s$;
\item[2.] $N$ times $y_0,x_0$;
\item[3.] for $i=1,\dots,h$: $N/2^{i-1}$ times $y_i,x_i$;
\item[4.] $N$ items $z$.
\end{enumerate}

\paragraph{Optimum.} We have $y_0+z+s+\sum_jv_j=S$, $2x_{i-1}+y_i=3A=S$ and $3x_h=3A=S$. The numbers of items ($x_0$: $2N$; $x_i$ and $y_i$: $N/2^{i-1}$) give a packing of $D$ into $N+\sum_{i=1}^hN/2^{i-1}+2N/(3q)=3N-4N/(3q)$ completely full bins, with distinct items in each bin. $k$ copies of this packing are valid, and the volume bound shows that they are optimal.

\paragraph{First Fit.} Call $x_i,y_i,z$ large (each is at least $x_0=A-q+1$) and $v_j,s$ small. Let $P=N+\sum_{i\ge1}N/2^{i-1}=3N-2N/q$ be the number of pairs in parts 2 and 3. A pair $x_i+y_i=2A+q$ leaves room $A-q<x_0$.

\emph{Copy 1.} Part 0: $a_j-1$ items $v_j$ fit in a bin ($(a_j-1)v_j\le S$ since $S\ge a_j(a_j-1)$) and leave room less than $S/a_j<v_j$; later items are not smaller than $v_j$. So there are $N/(a_j-1)$ bins per $j$, all closed. Part 1: $x_0$ opens a bin; then $s,x_0,s$ join it. After $x_0,s,x_0$ the room is $A+2q-2-s\ge s$; after the second $s$ it is $A+2q-2-2s<s<x_0$. So $N/2$ closed bins. Parts 2 and 3: each pair opens one bin, which stays closed to later large items. Part 4: every $z$ opens a bin, as $2z>S$. In total $c_rN+P+N=c_rN+4N-2N/q$ bins.

\emph{Invariant after copy $j$.} The last $N$ bins hold one $z$ each and nothing else; every other bin has room less than $x_0$; directly before those $N$ bins are the $P$ pair bins of copy $j$, each holding only its pair. This holds for $j=1$. Suppose it holds for $j$. In copy $j+1$:
\begin{itemize}
\item Every small item goes into a bin not later than the pair bins of copy $j$. Pair bins of copy $j$ contain no copy of a small item from copies up to $j$, so the copy rule does not exclude them. If a small item (of size at most $s$) fitted in none of them, each would hold small items of copy $j+1$ of total size more than $A-q-s\ge A/2$ (as $2(q+s)\le A$), together more than $PA/2\ge NA$ ($P=3N-2N/q\ge2N$ as $q\ge2$). But the small items of one copy have total size $N(S-y_0-z)<N(3A-A-3A/2)=NA/2$, a contradiction.
\item The items $x_0$ of part 1: only the $N$ bins with a $z$ have room at least $x_0$; there the room is $S-z\ge x_0$, and after one $x_0$ it is less than $S/2-x_0<x_0$ (as $4x_0>4(A-q)>3A$). So they fill the $N$ bins with $z$, one each (these bins hold only a $z$, so there is no copy conflict).
\item Now all bins have room less than $x_0$. So each pair of parts 2 and 3 opens one bin, closed afterwards, and each $z$ opens a bin. This gives $P+N=4N-2N/q$ new bins, and the invariant holds again.
\end{itemize}
Summing over the copies gives the formula. \hfill$\square$

\section{Explicit lists}\label{sec:lists}

\paragraph{$k=3$.} Capacity $S=675$, $102$ items in this order: $12\times[97]$, $12\times[218]$, $12\times(240,218)$, $12\times(239,219)$, $6\times(237,221)$, $3\times(233,225)$, $12\times[338]$. The total size is $22950=34\cdot675$. This list is a variant of the family of Theorem~\ref{thm:family} ($c=1/2$, a different order, no items $v_j$), checked by direct computation.

\emph{Optimum.} The $34$ full bins $12\times\{240,97,338\}$, $12\times\{218,218,239\}$, $6\times\{219,219,237\}$, $3\times\{221,221,233\}$ and $1\times\{225,225,225\}$ partition $D$ by item index. Used once per copy this packs $D^3$ into $102$ bins, all full, with distinct items in each bin; the volume $68850=102\cdot675$ gives $\OPT(D^3)=102$.

\emph{First Fit.} After copies $1,2,3$ it uses $51,96,141$ bins. In copy 1: $2$ bins of $6\times97$, $4$ bins of $3\times218$, $33$ pairs and $12$ bins of $338$. In each of copies 2 and 3 the items $97$ go in twos into $6$ further bins $\{240,218\}$ of copy 1 (room $217$), the items $218$ one each into the $12$ bins with $338$, and the $33$ pairs and the $12$ items $338$ open $45$ bins.

So $\FF_3=141$ and $141/102=47/34>11/8$, since $47\cdot8=376>34\cdot11=374$.

\paragraph{$k=4$.} Theorem~\ref{thm:family} with $h=4$, $r=1$, $N=72$, $A=4775$, $S=14325$ gives $702$ items ($A=4775$ satisfies all the inequalities listed in the construction, for example $2z=14326>S$); $\FF_4=319,598,877,1156$ bins after $1,2,3,4$ copies, and an explicit packing into $840$ full bins, so $\FF_4/\OPT=1156/840=289/210\approx1.3762>11/8$.

Both are absolute ratios on one list, so the conjectured value $11/8$ of \cite{BRS24} is exceeded for $k=3$ and $k=4$. The asymptotic ratio of the family also exceeds $11/8$, since $N$ can be any multiple of a fixed number, at $h=2$ for $k=3$ and at $h=4$ for $k=4$.

\section{Exhaustive table for at most 7 items}\label{sec:table}

The maximum of $\FF_k/\OPT$ over all lists with exactly $n$ items (exact $\OPT$):
\begin{center}
\begin{tabular}{lcccccc}
\toprule
$n$ & 2 & 3 & 4 & 5 & 6 & 7\\
\midrule
$k=2$ & 1 & 1 & 5/4 & 4/3 & 4/3 & 7/5\\
$k=3$ & 1 & 1 & 7/6 & 6/5 & 4/3 & 4/3\\
$k=4$ & 1 & 1 & 9/8 & 7/6 & 5/4 & 13/10\\
\bottomrule
\end{tabular}
\end{center}
First Fit and $\OPT$ depend only on the order of the items and on the family of feasible sets. After sorting by size these families are closed under deleting an item and under replacing an item by a smaller one, they contain all singletons, and they have no 2-summability violation (feasible $A_1,A_2$ and infeasible $B_1,B_2$ with the same multiset union). There are $17,92,994,28262$ such families for $n=4,5,6,7$, and integer sizes with maximum at most $4,6,10,18$ realise all of them, so the table covers all real sizes. Hence the least number of items $n^*$ with ratio above $11/8$ satisfies $8\le n^*\le102$ for $k=3$ and $8\le n^*\le702$ for $k=4$.

Scripts for all numbers (exact First Fit simulation of the family, explicit packings, the $102$-item list, and the exhaustive search) are in the repository \url{https://github.com/ssenge/LAIF} under \texttt{laif/first-fit-k-copies}.

The author chose the problems and is responsible for the content.

\end{document}